\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\title{The Lubell--Yamamoto--Meshalkin Inequality in Integer Form,\\
Its Exact Equality Criterion, and Extremal Sperner Families\\
(Formalized in Lean~4)}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems are machine-checked in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $\mathcal F$ be an antichain of subsets of $[n]=\{1,\dots,n\}$. We give a self-contained, machine-checked treatment of the Lubell--Yamamoto--Meshalkin (LYM) inequality in the denominator-free integer form
\[
  \sum_{A\in\mathcal F}|A|!\,(n-|A|)!\;\le\; n!,
\]
obtained by double counting the permutations of $[n]$ whose initial segment equals a given set $A$ (there are exactly $|A|!(n-|A|)!$ of them). We prove that equality holds if and only if every maximal chain (permutation) meets $\mathcal F$. From the inequality and the unimodality of binomial coefficients we derive Sperner's theorem $|\mathcal F|\le\binom{n}{\lfloor n/2\rfloor}$, show that it is sharp, and prove the following extremal statements: for even $n$, an antichain has $\binom{n}{n/2}$ members if and only if it is the middle layer; for odd $n$, every antichain of maximum size consists of sets of size $\lfloor n/2\rfloor$ or $\lfloor n/2\rfloor+1$. (We do not formalize the further statement that in the odd case $\mathcal F$ is a single layer.) All results are verified in Lean~4.37.1 with no external libraries, no \texttt{sorry}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the source is included in the ancillary directory.
\end{abstract}

\section{Introduction}

A family $\mathcal F\subseteq 2^{[n]}$ is an \emph{antichain} (Sperner family) if no member is properly contained in another. Sperner \cite{Sperner1928} proved $|\mathcal F|\le\binom{n}{\lfloor n/2\rfloor}$. The inequality of Lubell \cite{Lubell1966}, Yamamoto \cite{Yamamoto1954} and Meshalkin \cite{Meshalkin1963},
\begin{equation}\label{eq:lym}
  \sum_{A\in\mathcal F}\binom{n}{|A|}^{-1}\le 1,
\end{equation}
strengthens it, and Lubell's permutation argument is the standard proof (see \cite{Bollobas1986}). Multiplying \eqref{eq:lym} by $n!$ and using $\binom{n}{k}^{-1}n!=k!(n-k)!$ removes all denominators and yields an inequality in the natural numbers, which is the form we formalize. Everything below is proved from first principles in Lean~4, including factorials, binomial coefficients, the enumeration of all permutations of $[n]$ and of all $k$-subsets.

\paragraph{Results.} Write $\mathrm{w}(A)=|A|!\,(n-|A|)!$.
\begin{theorem}[LYM, integer form]\label{thm:lym}
If $\mathcal F\subseteq 2^{[n]}$ is an antichain then $\sum_{A\in\mathcal F}\mathrm w(A)\le n!$.
\end{theorem}
\begin{theorem}[Equality criterion]\label{thm:eq}
For an antichain $\mathcal F$, $\sum_{A\in\mathcal F}\mathrm w(A)=n!$ if and only if for every permutation $\pi$ of $[n]$ some initial segment $\{\pi(1),\dots,\pi(j)\}$ belongs to $\mathcal F$.
\end{theorem}
\begin{theorem}[Sperner, with sharpness and extremal families]\label{thm:sperner}
Let $\mathcal F$ be an antichain on $[n]$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
 \item $|\mathcal F|\le\binom{n}{\lfloor n/2\rfloor}$, and the middle layer $\{A:|A|=\lfloor n/2\rfloor\}$ is an antichain of exactly this size.
 \item If $n$ is even, then $|\mathcal F|=\binom{n}{n/2}$ if and only if $\mathcal F=\{A:|A|=n/2\}$.
 \item If $n$ is odd and $|\mathcal F|=\binom{n}{\lfloor n/2\rfloor}$, then every $A\in\mathcal F$ has $|A|\in\{\lfloor n/2\rfloor,\lfloor n/2\rfloor+1\}$.
\end{enumerate}
\end{theorem}

\section{Counting permutations with a prescribed initial segment}

For a permutation $\pi=(\pi_1,\dots,\pi_n)$ of $[n]$ and $A\subseteq[n]$ say that $A$ is a \emph{prefix set} of $\pi$ if $A=\{\pi_1,\dots,\pi_{|A|}\}$.

\begin{lemma}\label{lem:count}
For every $A\subseteq[n]$, exactly $|A|!\,(n-|A|)!$ permutations of $[n]$ have $A$ as a prefix set.
\end{lemma}
\begin{proof}
A permutation has prefix set $A$ iff its first $|A|$ entries form an arrangement of $A$ and its remaining $n-|A|$ entries an arrangement of $[n]\setminus A$. The map sending a pair (arrangement of $A$, arrangement of $[n]\setminus A$) to the concatenation is injective and its image is precisely the set in question. There are $|A|!$ and $(n-|A|)!$ arrangements respectively.
\end{proof}

\begin{lemma}\label{lem:comparable}
If $A$ and $B$ are prefix sets of the same permutation, then $A\subseteq B$ or $B\subseteq A$.
\end{lemma}
\begin{proof}
If $|A|\le|B|$ then $A=\{\pi_1,\dots,\pi_{|A|}\}\subseteq\{\pi_1,\dots,\pi_{|B|}\}=B$; otherwise symmetrically.
\end{proof}

\section{Proof of Theorems~\ref{thm:lym} and~\ref{thm:eq}}

Let $\mathcal F$ be an antichain and let $P_A$ denote the set of permutations having $A$ as a prefix set. By Lemma~\ref{lem:comparable}, and because distinct members of an antichain are incomparable, the sets $P_A$ ($A\in\mathcal F$) are pairwise disjoint subsets of the $n!$ permutations. Hence
\[
  \sum_{A\in\mathcal F}|P_A|\;=\;\Bigl|\bigsqcup_{A\in\mathcal F}P_A\Bigr|\;\le\;n!,
\]
and Lemma~\ref{lem:count} gives Theorem~\ref{thm:lym}. Equality holds iff the disjoint union is all of $S_n$, i.e.\ iff every permutation has some $A\in\mathcal F$ as a prefix set, which is Theorem~\ref{thm:eq}. (In Lean this is a single lemma about a list $l$ of indices and a duplicate-free list $U$ with pairwise disjoint filters, stating that $\sum_a|U\upharpoonright P_a|\le|U|$, with equality iff every element of $U$ satisfies some $P_a$.)

\begin{remark}
Every complete layer $\{A:|A|=k\}$ is an antichain and satisfies equality in Theorem~\ref{thm:lym}, as do many other maximal antichains. The verified examples in Table~\ref{tab:ex} illustrate this.
\end{remark}

\section{Binomial unimodality and Sperner's theorem}

\begin{lemma}\label{lem:unimodal}
For $0\le k\le n$, $\binom nk\le\binom{n}{\lfloor n/2\rfloor}$. If $n$ is even, equality holds iff $k=n/2$; if $n$ is odd, iff $k\in\{\lfloor n/2\rfloor,\lfloor n/2\rfloor+1\}$.
\end{lemma}
\begin{proof}
From $\binom nk(n-k)=\binom n{k+1}(k+1)$ one gets $\binom n{k+1}>\binom nk$ for $k<\lfloor n/2\rfloor$ when $n-k>k+1$, and $\binom n{k+1}=\binom nk$ exactly when $n=2k+1$. The symmetry $\binom nk=\binom n{n-k}$ handles $k$ above the middle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sperner}]
Put $m=\lfloor n/2\rfloor$ and $w_m=m!\,(n-m)!$, so $\binom nm w_m=n!$. By Lemma~\ref{lem:unimodal} and $\binom nk k!(n-k)!=n!$ we have $w_m\le \mathrm w(A)$ for every $A$, with equality iff $\binom n{|A|}=\binom nm$. Therefore
\[
  |\mathcal F|\,w_m\;\le\;\sum_{A\in\mathcal F}\mathrm w(A)\;\le\;n!\;=\;\tbinom nm w_m,
\]
and $|\mathcal F|\le\binom nm$, proving the first part of (i). A layer is an antichain because two subsets of equal cardinality, one contained in the other, coincide; the middle layer has $\binom nm$ members.

If $|\mathcal F|=\binom nm$, both inequalities above are equalities, so $\sum_{A}\mathrm w(A)=|\mathcal F|w_m$ and, termwise, $\mathrm w(A)=w_m$ for each $A\in\mathcal F$, i.e.\ $\binom n{|A|}=\binom nm$. By Lemma~\ref{lem:unimodal}, $|A|=n/2$ for even $n$ and $|A|\in\{m,m+1\}$ for odd $n$, proving (iii) and the forward direction of (ii). For even $n$, $\mathcal F$ is then a duplicate-free subfamily of the middle layer of the same cardinality $\binom n{n/2}$, hence equals it. Conversely, the middle layer has $\binom n{n/2}$ members.
\end{proof}

\section{Examples}

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $n!$ & $\binom{n}{\lfloor n/2\rfloor}$ & $\mathrm{LYM}(\text{layer } \lfloor n/2\rfloor)$ & $\mathrm{LYM}(\text{layer } \lfloor n/2\rfloor{+}1)$ & $|\text{layer }\lfloor n/2\rfloor{+}1|$\\
\midrule
2 & 2 & 2 & 2 & 2 & 1\\
3 & 6 & 3 & 6 & 6 & 3\\
4 & 24 & 6 & 24 & 24 & 4\\
5 & 120 & 10 & 120 & 120 & 10\\
6 & 720 & 20 & 720 & 720 & 15\\
\bottomrule
\end{tabular}
\caption{Values computed in Lean by \texttt{\#eval}. Here $\mathrm{LYM}(\mathcal F)=\sum_{A\in\mathcal F}|A|!(n-|A|)!$; each full layer gives equality in Theorem~\ref{thm:lym}. For $n=2$ the layer $\{A:|A|=2\}$ is the single set $[2]$, of size $1<\binom21$, consistent with Theorem~\ref{thm:sperner}(ii). For odd $n=3,5$ the two middle layers both attain $\binom{n}{\lfloor n/2\rfloor}$.}
\label{tab:ex}
\end{table}

\section{Formal verification}

All definitions and theorems are formalized in Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) without Mathlib, in the namespace \texttt{HexagonPapers.Paper21}. The ancillary directory \texttt{anc/} contains \texttt{Paper21.lean}, \texttt{lean-toolchain}, \texttt{lakefile.toml} and \texttt{LICENSE}; \texttt{lake build} checks everything. Subsets of $[n]$ are represented by an inductive type of Boolean vectors, permutations by an explicitly constructed duplicate-free list of all permutations of \texttt{List.finRange n}. The audit \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} for every theorem below, and the source contains no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide} or user axioms.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Lemma~\ref{lem:count} & \texttt{count\_perms\_with\_prefix}\\
Lemma~\ref{lem:comparable} & \texttt{isPrefixSet\_comparable}\\
Theorem~\ref{thm:lym} & \texttt{lym\_inequality}\\
Theorem~\ref{thm:eq} & \texttt{lym\_eq\_iff\_covers\_chains}\\
Lemma~\ref{lem:unimodal} & \texttt{choose\_le\_middle}, \texttt{choose\_eq\_middle\_even}, \texttt{choose\_eq\_middle\_odd}\\
Theorem~\ref{thm:sperner}(i) & \texttt{sperner}, \texttt{layer\_isAntichain}, \texttt{sperner\_sharp}\\
Theorem~\ref{thm:sperner}(ii) & \texttt{sperner\_eq\_even\_layer}, \texttt{sperner\_eq\_even\_iff\_layer}\\
Theorem~\ref{thm:sperner}(iii) & \texttt{sperner\_eq\_odd\_cards}\\
\bottomrule
\end{tabular}
\caption{Correspondence between the results of this paper and Lean declarations.}
\end{table}

\end{document}